\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=235mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the sixty-ninth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\mylink}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]

\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\artanh}{\operatorname{artanh}}

\newcommand{\calD}{\mathcal D}
\newcommand{\calA}{\mathcal A}
\newcommand{\calR}{\mathcal R}
\newcommand{\calS}{\mathcal S}
\newcommand{\calF}{\mathcal F}
\newcommand{\calK}{\mathcal K}

\newcommand{\xabs}[1]{\left|#1\right|}

\newcommand{\ind}{\mathbf1}
\hypersetup{pdftitle={CGI 69 — How Much Does Adapting a Rational Formula Save in Low-Rank Updates of Fractional Matrix Powers?}}
\title[CGI 69 --- Three minimax errors for fractional powers]{CGI 69 --- How Much Does Adapting a Rational\\ Formula Save in Low-Rank Updates\\ of Fractional Matrix Powers?}
\begin{document}
\begin{abstract}
Consider \(A^\theta X-XB^\theta\) for positive semidefinite matrices and a
contraction \(X\), with \(AX-XB\) of norm at most one and rank
at most \(r\). We compare approximation by a matrix of rank
at most \(rm\), by a degree-\(m\) rational function chosen for
the input, and by one rational function for all inputs.
For \(0<\theta<1\) set \(M=2\pi\sqrt{\theta(1-\theta)m}\).
The three worst errors have orders
\(M^{-\theta}\ee^{-M}\), \(a^\theta\ee^{-M}\) and
\(M^\theta\ee^{-M}\), where
\(a=\min\{M,\max\{\log(2+r),r/M\}\}\).
The bounds are uniform in \(r\). Positive semidefinite updates give all
three lower bounds. Positive sums of resolvent kernels attain
both rational rates. For the input-dependent rational problem,
a trace norm constraint gives the same order as the rank constraint.
\end{abstract}
\maketitle

\noindent\textbf{Two diagonal inputs.}
Suppose that the input is one of
\[
 A_1=\diag(0,1/4,1),\qquad A_2=\diag(1/1024,1/64,1/16).
\]
Take \(B=0\), \(X=I\), input rank bound \(r=3\) and degree budget
\(m=1\). We approximate \(\sqrt A\) in operator norm. A rational
rule returns \(R(A)-R(0)I\), where the numerator and denominator
of \(R\) have degree at most one. The smallest possible worst
errors on these two inputs are
\[
\begin{array}{@{}lc@{}}
\toprule
\text{Choice of approximation} & \text{Error}\\
\midrule
\text{Any matrix of rank at most three} & 0\\
\text{One rational rule chosen after seeing the input} & 1/64\\
\text{One rational rule fixed for both inputs} & 1/16\\
\bottomrule
\end{array}
\]
The fixed rule \(R(x)=135x/(32+112x)\) attains the last value.
For the middle row, take \(3x/(1+2x)\) on the first input and
\(R(16x)/4\) on the second. This cuts the worst error by
\(75\%\) on the pair. Section~\ref{sec:main} proves optimality.

\medskip
\noindent\textbf{Half of the extra degree.}
For matrices of arbitrary size, fix the input rank bound \(r\)
and a power \(0<\theta<1\). To attain absolute error \(\varepsilon\)
on the full class, let \(m_{\calS},m_{\calA},m_{\calF}\) be the
least budgets for the three choices above, in that order.
The free matrix has rank budget \(rm\), and each formula has
degree budget \(m\). Corollary~\ref{cor:cost} gives
\[
 \lim_{\varepsilon\downarrow0}
 \frac{m_{\calF}-m_{\calA}}{m_{\calF}-m_{\calS}}=\frac12 .
\]
Adapting the formula saves asymptotically half the extra degree
that a fixed rule costs over the free matrix benchmark.
The ratios of the three total budgets tend to one.

\section{Three choices of approximant}\label{sec:main}

Changing a positive matrix by rank one can change its square
root by full rank. Suppose that \(m\) output directions are
available. How much accuracy is lost if the approximation must
come from a single rational function applied to both matrices?
How much more is lost if that function has to be chosen before
the matrices are known?

For a square root and input rank one the three errors, in the
order of increasing restrictions, are comparable to
\[
 m^{-1/4}\ee^{-\pi\sqrt m},\qquad
 \ee^{-\pi\sqrt m},\qquad m^{1/4}\ee^{-\pi\sqrt m}.
\]
For variable input rank the middle error has two changes of
scale. We give the three estimates under a common normalization.

Let \(A,B\) be complex positive semidefinite matrices of arbitrary
finite orders. A rectangular matrix \(X\) maps the space of \(B\)
into that of \(A\). For a scalar function \(g\) on \([0,\infty)\)
write
\[
 Y_g=g(A)X-Xg(B),\qquad D=AX-XB.
\]
Use \(\norm{\cdot}\) for the operator norm, \(\norm{\cdot}_1\)
for the trace norm and \(\norm{\cdot}_{\rm F}\) for the Frobenius
norm. Write \(s_j\) for the singular values in decreasing order,
with zeros appended. For integers \(r,m\ge1\), our class is
\[
 \calD_r=\{(A,B,X):\ \norm X\le1,\ \norm D\le1,\ \rank D\le r\}.
\]
There is no common upper spectral bound. Let \(\calD_r^+\) be
the subclass with \(X=I,\ A\ge B\). Put
\begin{equation}\label{eq:scale}
 \begin{gathered}
 f(x)=x^\theta,\quad 0<\theta<1,\quad
 \beta=1-\theta,\quad \sigma=\theta\beta,\\
 M=2\pi\sqrt{\sigma m},\qquad
 a_{r,m}=\min\{M,\max\{\log(2+r),r/M\}\}.
 \end{gathered}
\end{equation}
The class \(\calR_m\) consists of complex rational functions of
numerator and denominator degrees at most \(m\), with no pole
on the nonnegative axis. Define
\begin{equation}\label{eq:errors}
 \begin{aligned}
 \calS_{r,m}
     &=\sup_{\calD_r}\ \inf_{\rank L\le rm}\norm{Y_f-L}
       =\sup_{\calD_r}s_{rm+1}(Y_f),\\
 \calA_{r,m}
     &=\sup_{\calD_r}\ \inf_{R\in\calR_m}\norm{Y_{f-R}},\\
 \calF_{r,m}
     &=\inf_{R\in\calR_m}\ \sup_{\calD_r}\norm{Y_{f-R}} .
 \end{aligned}
\end{equation}
For the singular value formula, truncate the singular value
decomposition. If \(s_{rm+1}(Y_f)>0\), the span of the
first \(rm+1\) right singular vectors meets \(\ker L\) nontrivially.
Testing there gives the reverse bound. Every
\(R\in\calR_m\) gives \(\rank Y_R\le rm\), as we verify below.
Hence \(\calS_{r,m}\le\calA_{r,m}\le\calF_{r,m}\).

\begin{thm}[Three minimax errors]\label{thm:main}
For all sufficiently large \(m\), uniformly in \(r\ge1\),
\begin{equation}\label{eq:rates}
 \boxed{\quad
 \calS_{r,m}\asymp M^{-\theta}\ee^{-M},\qquad
 \calA_{r,m}\asymp a_{r,m}^\theta\ee^{-M},\qquad
 \calF_{r,m}\asymp M^\theta\ee^{-M}.\quad}
\end{equation}
All three estimates also hold on \(\calD_r^+\).
The first holds also with \(s_{rm+p}\) for any \(1\le p\le r\).
For both rational upper bounds one may use
\begin{equation}\label{eq:positive}
 R(x)=\sum_{j=1}^n d_j\,\frac{x}{x+s_j},\qquad
 d_j,s_j>0,\qquad n\le m .
\end{equation}
The fixed function works simultaneously at every rank.
\end{thm}

Here and below \(C,c\) denote positive constants which may
change from line to line. The constants in \(\lesssim,\asymp\)
and the threshold for \(m\) may depend on \(\theta\).
They can be taken uniform on each compact subinterval of
\(0<\theta<1\).

\begin{thm}[Two changes to the admissible class]\label{thm:extended}
In the second and third lines of \eqref{eq:errors}, replacing
\(\rank D\le r\) by \(\norm D_1\le r\) preserves
\eqref{eq:rates}. This assertion concerns approximation error.
The rank of \(Y_R\) can now exceed \(rm\).

For the lower bound on \(\calA_{r,m}\) on \(\calD_r^+\), let
\(N\) denote the matrix order. Even after seeing the input one
may change the rational function at up to \(b_N\) nonnegative
points, for any prescribed sequence \(b_N=o(N)\) at fixed \(m,r\). Poles on
the nonnegative axis are allowed if included among the changed
points. The lower bound is independent of the sequence \(b_N\).

On either original class the estimates for \(\calA_{r,m}\)
and \(\calF_{r,m}\) also hold if the rational functions are
replaced by all scalar rules \(g\) satisfying
\(\rank Y_g\le rm\) on the entire class.
\end{thm}

For fixed \(r\), a rational function chosen for the data gains
a factor of order \(M^\theta\) over the fixed rule, and a free
rank-\(rm\) matrix gains another such factor. More generally,
\[
 a_{r,m}\asymp
 \begin{cases}
  \log(2+r),&1\le r\le M\log M,\\
  r/M,&M\log M\le r\le M^2,\\
  M,&r\ge M^2 .
 \end{cases}
\]
Thus at ranks of order \(m\) the two rational prescriptions
agree up to constants. These comparisons charge the degree of
the scalar function. They allow full access to the input when
choosing an approximant in the first two problems.

\subsection*{Why the two-input values are sharp}
An unrestricted matrix of rank at most three represents either
square root exactly. Direct substitution gives the stated upper
bounds for the formulas. For the lower bounds, take the three
points \(x_1=1/64,\ x_2=1/4,\ x_3=1\). Put \(y_i=R(x_i)-R(0)\).
For a nonconstant fraction of type \((1,1)\), \(1/y_i\) is affine
in \(1/x_i\). Hence
\[
  1/y_1+20/y_3=21/y_2 .
\]
For \(t>d>0\), inversion of the disk \(\abs{y-t}<d\) gives
\(1/(t+d)<\Rea(1/y)<1/(t-d)\). If all three errors were less
than \(1/16\), the real part of the left side would be less than
\(16+20(16/15)=112/3\), while that of the right side would exceed
\(21(16/9)=112/3\). A constant rule gives zero output and fails
as well. The union of the spectra contains these three points.
The spectrum of \(A_2\) consists of the same points divided by
\(16\), so rescaling the argument and the square root gives
the lower bound \(1/64\) for that input alone.

\subsection*{Earlier work}
Stahl's theorem \cite{Stahl} gives the sharp asymptotic of the
best scalar rational error for a power on \([0,1]\).
Trefethen, Nakatsukasa and Weideman \cite{TNW} analyze tapered
exponential clustering. Herremans, Huybrechs and Trefethen
\cite{HHT} study rational approximation of endpoint singularities
with a separate approximation of the smooth part.
Aceto and Novati \cite{AN} study rational approximation of
fractional powers of positive operators by quadrature.

Low-rank updates of matrix functions and rational Krylov methods
are treated by Beckermann, Kressner and Schweitzer \cite{BKS}
and Beckermann, Cortinovis, Kressner and Schweitzer \cite{BCKS}.
Beckermann and Townsend \cite{BT} estimate singular values using
displacement structure. Aleksandrov and Peller \cite{AP} treat
perturbations of operators in Schatten classes for general
function classes. The problem here asks for the dependence on
the degree and the input rank for one fractional power, with a
norm constraint and variable spectral range. In particular,
the order of the two optimizations in \eqref{eq:errors}
affects the answer.

For comparison, the Ky Fan bound of \cite{H56} gives
\(\sum_{i=1}^j s_i(Y_f)\le r\) here, hence
\(s_{rm+p}(Y_f)\le r/(rm+p)\). The counting result in
\cite{H62} concerns one resolvent kernel. The first estimate in
\eqref{eq:rates} gives the rate of decay for the power
obtained by integrating such kernels. We prove all three estimates
directly.

On a fixed compact spectral interval, with only a rank constraint,
\cite[Theorem 1.1]{H67} identifies the free error for operator
monotone functions with twice the best scalar rational error.
A single best scalar rule attains that bound. Under the norm
constraint here the spectra can extend arbitrarily far.
For the square root with \(X=I\), \cite[Theorems 1.1 and 1.2]{H68}
gives the sharp rank-one asymptotic and the first strict gain
from coupling two input directions. Theorem~\ref{thm:main}
compares three choices of approximation for all fractional powers
and gives bounds uniform in the input rank.

\subsection*{Proof outline}
We first bound single singular values by approximating a curve
of exponentials. Direct sums of one positive rank-one example give the matching
lower bound. For rational approximation, a logarithmic integral
charges each pole a bounded amount. To obtain the rank dependence
we put many tests into the same pair of matrices. The upper
bound uses positive quadrature. A measure formed from the spectral
components of \(D\) controls where that quadrature needs more
nodes. A triangular projection accounts for the logarithm of the
rank in both bounds.

\section{Rank and positivity}\label{sec:rank}

\begin{lem}\label{lem:rules}
For \(R\in\calR_m\), one has \(\rank Y_R\le m\rank D\).
Conversely, if a complex scalar function \(g\) satisfies
\(\rank Y_g\le rm\) on \(\calD_r^+\), then outside at most
\(2m+1\) points \(g\) equals a rational function of type
\((m,m)\).
\end{lem}
\begin{proof}
Write \(R=P/Q\). Expand
\[
 \frac{P(x)Q(y)-Q(x)P(y)}{x-y}
          =\sum_{i=0}^{m-1}x^i p_i(y).
\]
Then \(Q(A)Y_R Q(B)=\sum_i A^i D p_i(B)\), proving the first part.

For the converse, take two finite disjoint lists of distinct
nonnegative numbers \(x_i,y_j\). We claim that
\begin{equation}\label{eq:loewner}
 \rank\left[\frac{g(x_i)-g(y_j)}{x_i-y_j}\right]_{ij}\le m.
\end{equation}
Interchange the lists if needed so no \(x_i\) is zero.
Make the \(x_i\) right endpoints and the \(y_j\) left endpoints
of disjoint short intervals on \([0,\infty)\), of total length
at most one. Write their endpoints as
\(b_1<a_1<b_2<a_2<\cdots<b_k<a_k\).
With \(B=\diag(b_i)\) and \(A=B+uu^*\), choose
\[
 u_i^2=-\prod_l(b_i-a_l)\Big/\prod_{j\ne i}(b_i-b_j)>0 .
\]
Partial fractions of \(\prod(z-a_l)/\prod(z-b_l)\) and the
determinant lemma give the spectrum \(a_i\) of \(A\) and
\(\norm u^2=\sum_i(a_i-b_i)\le1\).
In the two eigenbases \(A-B\) has nonvanishing left and right
rank-one factors, since the spectra are disjoint. Thus
\(g(A)-g(B)\) is the divided difference matrix on \(a,b\)
multiplied by invertible diagonal matrices. Take \(r\) copies
and restrict to the prescribed endpoints to obtain
\eqref{eq:loewner}.

Fix \(m+1\) column points \(y_j\). The corresponding column
functions on the complement are dependent, since otherwise
finitely many evaluations would have full column rank. For some
nonzero vector \(c\) we obtain
\[
 g(x)=\frac{\sum_j c_j g(y_j)/(x-y_j)}
             {\sum_j c_j/(x-y_j)} .
\]
The denominator is not identically zero by its residues.
Clearing denominators excludes at most \(m\) more points besides
the \(m+1\) original ones.
\end{proof}

For real \(x\ge0\), put \(\gamma_\theta=\sin(\pi\theta)/\pi\).
The beta integral gives
\begin{equation}\label{eq:beta}
 x^\theta=\gamma_\theta\int_0^\infty
           \frac{x}{x+s}s^{\theta-1}\,\dd s .
\end{equation}
Each kernel is operator monotone by order reversal under
inversion, so the same is true of \(f\).

\begin{lem}\label{lem:cayley}
For every \(j\) the supremum of \(s_j(Y_f)\) over \(\calD_r\)
is at most \(2^\theta\) times its supremum over \(\calD_r^+\).
\end{lem}
\begin{proof}
On the direct sum put \(M_0=A\oplus B\) and
\[
 J=\begin{pmatrix}0&X\\-X^*&0\end{pmatrix},\qquad
 U=(I+J)(I-J)^{-1},\quad C=\sqrt2(I-J)^{-1},\quad
 N=UM_0U^*.
\]
Then \(U\) is unitary and \(I\le CC^*\le2I\). For real \(g\),
direct multiplication yields
\[
 g(M_0)-g(N)=C
  \begin{pmatrix}0&Y_g\\Y_g^*&0\end{pmatrix}C^* .
\]
For \(g(x)=x\), inertia gives \(D_0=(M_0-N)_+\) of rank at
most \(r\) and norm at most two. For \(g=f\), every positive
singular value of \(Y_f\) is a positive eigenvalue of the middle
matrix, with multiplicity. On any space where that matrix is
strictly above \(tI\), \(t>0\), its congruence is strictly above
\(tI\) on the image by \(C^{-*}\), since \(\norm{C^{-*}}\le1\).
Finally \(M_0\le N+D_0\), so
\[
 f(M_0)-f(N)\le f(N+D_0)-f(N).
\]
Apply the min--max principle and divide \(N+D_0,N\) by two.
\end{proof}

\section{Two estimates for a curve of exponentials}\label{sec:potential}

For \(z>0\) put \(w_z(t)=\sqrt{2z}\,\ee^{-zt}\) in \(L^2(0,\infty)\).
The inner product of \(w_{\exp u}\) and \(w_{\exp v}\) is
\(k(u-v)=\sech((u-v)/2)\). For \(z_i=\ee^{t_i}\) with distinct
\(t_i\), the Cauchy determinant and its cofactors give
\begin{align}
 \dist(w_{\exp t},\operatorname{span}\{w_{z_i}\}) &=
       \prod_i\abs{\tanh((t-t_i)/2)},\label{eq:proj}\\
 \abs{(K^{-1})_{ij}}&=L_i L_j K_{ij},\qquad
 K_{ij}=k(t_i-t_j),\quad
 L_i=\prod_{j\ne i}\coth(\abs{t_i-t_j}/2).
 \label{eq:cinv}
\end{align}
Indeed the squared distance is the ratio of the Gram determinants
after and before adjoining the point. Repeated nodes in
\eqref{eq:proj} mean that consecutive derivatives in \(z\)
are included. Divided differences converge in \(L^2\) to these
derivatives divided by factorials. The limit vectors are independent,
being exponential polynomials with consecutive degrees at each
distinct exponent. Thus the projections converge as well.

Use the potential
\[
 g(v)=\log\coth(v/2)=2\sum_{j\ge1,\ j\ {\rm odd}}\ee^{-jv}/j
 \quad(v>0).
\]
Then \(-g'(v)=1/\sinh v\),
\(\int_\R g(\abs v)\,\dd v=\pi^2/2\), and
\(\int_\R\abs v g(\abs v)\,\dd v<\infty\).

\begin{lem}[Midpoint estimates]\label{lem:mid}
Let \(\rho\ge0\) be a compactly supported \(1\)-Lipschitz density
on the line or on \([0,\infty)\), positive in the interior of a
single support interval and of integer mass \(N\). At a half-line
endpoint the Lipschitz condition is one-sided. Choose \(t_i\)
of cumulative masses \(i-1/2\), \(1\le i\le N\). Then, throughout
the domain,
\begin{equation}\label{eq:mid1}
 \sum_i g(\abs{t-t_i})\ge
    \int g(\abs{t-v})\rho(v)\,\dd v-C .
\end{equation}
For a density on the whole line, at each node one has
\begin{equation}\label{eq:mid2}
 \sum_{j\ne i}g(\abs{t_i-t_j})\le
       \tfrac{\pi^2}{2}\rho(t_i)-\log\rho(t_i)+C .
\end{equation}
The constant is absolute.
\end{lem}
\begin{proof}
Let \(A\) be the cumulative mass, extended by zero to the left
of the domain. Off the nodes, let \(N(h),B(h)\) count the nodes
and the mass in \([t-h,t+h]\). By layer integration the difference
between the discrete and continuous potentials is
\[
 \int_0^\infty\frac{N(h)-B(h)}{\sinh h}\,\dd h,\qquad
 N(h)-B(h)=\chi(A(t+h))-\chi(A(t-h)),
\]
where \(\chi(v)=\lfloor v+1/2\rfloor-v\). Endpoints of integration
with ambiguous counts have measure zero. For \(h\ge1\) the bound
\(\abs{N-B}\le1\) suffices. For \(h\le1\) put \(R=\rho(t)\).
If \(R\le2\), then \(B(h)\le6h\) and \(N(h)\ge0\). If \(R>2\),
the same argument with \(B(h)\le2(R+1)h\) works up to \(1/R\).

On \([1/R,1]\) we may replace \(1/\sinh h\) by \(1/h\) at a bounded
cost. In each term use \(w=\abs{A(t\pm h)-A(t)}\), stopping the
left term at the half-line endpoint, beyond which \(\chi(0)=0\).
Where the term occurs,
\[
 w=Rh+O(h^2),\qquad w'=R+O(h),\qquad
 \left|\frac1h-\frac{w'}w\right|\le C/R .
\]
The new lower limit is at least \(1/2\).
The integral of \(\chi(A(t)\pm w)/w\) is bounded uniformly by
integration by parts, since \(\chi\) has mean zero and a bounded
periodic primitive. This proves \eqref{eq:mid1}. At a node its
left side is infinite.

For the second assertion, fix a node \(t_i\). In either direction
the number of other nodes up to distance \(h\) is the integer
part of the mass \(B_\pm(h)\) on that side, almost everywhere.
Thus the continuous potential exceeds the sum without the node by
\[
 \sum_\pm\int_0^\infty \frac{\{B_\pm(h)\}}{\sinh h}\,\dd h .
\]
For \(R=\rho(t_i)>2\), keep only \([1/R,1]\), use the same
change of variables and split the fractional part into \(1/2\)
and a mean-zero periodic function. Each side contributes at least
\(\tfrac12\log R-C\). For \(R\le2\) nonnegativity is enough.
Finally the continuous potential is at most
\(\pi^2 R/2+\int_\R\abs v g(\abs v)\,\dd v\) by Lipschitz
continuity.
\end{proof}

\begin{cor}\label{cor:curve}
For every integer \(q\ge1\) there is a subspace \(V_q\) of
dimension at most \(q\) such that
\begin{equation}\label{eq:curve}
 \sup_{t\ge0}\ee^{-\beta t}\dist(w_{\exp t},V_q)
       \lesssim \exp(-\pi\sqrt{\beta q}) .
\end{equation}
\end{cor}
\begin{proof}
For \(q\ge4\), put \(N=\lfloor(\sqrt q-1)^2\rfloor\) and
\(H=\pi\sqrt{\beta N}\). Use \(N\) midpoint nodes for
\(\rho(t)=2(H-\beta t)_+/\pi^2\) on the half-line. The mass is
\(N\). By comparison with the constant \(\rho(t)\) on the line,
the integral in \eqref{eq:mid1} is at least
\[
 H-\beta t-C-\frac{2H}{\pi^2}\int_t^\infty g(v)\,\dd v .
\]
The series for \(g\) gives \(\int_t^\infty g(v)\,\dd v\le g(t)\).
Adjoin \(\lceil2H/\pi^2\rceil\) nodes at zero. The total is at
most \(q\), and \(H=\pi\sqrt{\beta q}+O(1)\).
Now use \eqref{eq:proj} and \eqref{eq:mid1}. A larger constant
covers smaller \(q\).
\end{proof}

\section{Arbitrary low-rank matrices}\label{sec:mat}

\subsection{Upper bound}
By Lemma~\ref{lem:cayley} we can work with \(A=B+UU^*\), where
\(U\) has \(r\) columns and \(\norm U\le1\). Split
\eqref{eq:beta} at \(\eta>0\) into \(f_-\) and \(f_+\). Both
differences are positive semidefinite. For \(h(x)=\eta x/(\eta+x)\),
substitution \(s=\eta t/(\eta+t)\) in the integral for \(h(x)^\theta\)
gives
\[
 h(x)^\theta=\gamma_\theta\int_0^\eta
   \frac{x}{x+s}s^{\theta-1}(1-s/\eta)^{-\theta}\,\dd s .
\]
It follows that \(Y_{f_-}\le h(A)^\theta-h(B)^\theta\).
The spectra of \(h(A)/\eta,h(B)/\eta\) are in \([0,1]\) and
their difference has rank at most \(r\). Hence for \(l\ge1\),
\begin{equation}\label{eq:low}
 s_{rl+1}(Y_{f_-})\lesssim\eta^\theta
                             \exp(-2\pi\sqrt{\theta l}).
\end{equation}
Indeed, apply a type-\((l,l)\) rational approximant to the two
scaled matrices and use the rank calculation in
Lemma~\ref{lem:rules}. Only a uniform scalar error bound on the
compact interval is needed. This bound follows from Stahl
\cite{Stahl}. Appendix~\ref{sec:compact} gives a direct construction
with locally uniform constants.

For the upper part, set \(R_s=(B+sI)^{-1}\) and \(C_0=B+\eta I/2\).
The inverse formula for a finite-rank change gives
\begin{align*}
 Y_{f_+}&=\gamma_\theta\int_\eta^\infty
 s^\theta R_s U(I+U^*R_s U)^{-1}U^*R_s\,\dd s\\
 &\le 2^\theta\gamma_\theta\int_0^\infty t^\theta
 (C_0+tI)^{-1}UU^*(C_0+tI)^{-1}\,\dd t .
\end{align*}
Here \(t=s-\eta/2\) and \(s\le2t\) on the original range.
In the eigenbasis of \(C_0\), the last integral with coefficient
\(\gamma_\theta\) is the entrywise product of \(UU^*\) with
\[
 \gamma_\theta\int_0^\infty\frac{t^\theta}{(x+t)(y+t)}\,\dd t
  =(xy)^{-\beta/2}k_\theta(\log x-\log y),\qquad
 k_\theta(u)=\frac{\sinh(\theta u/2)}{\sinh(u/2)} ,
\]
with the continuous value at zero. Using the transform with
phase \(\ee^{-\ii\xi u}\), we have
\begin{equation}\label{eq:fft}
 \widehat k_\theta(\xi)=\frac{2\pi\sin(\pi\theta)}
               {\cosh(2\pi\xi)+\cos(\pi\theta)}
       \lesssim\widehat k_{1/2}(\xi).
\end{equation}
Indeed, put \(t=\ee^v\). After removing the diagonal factors the
kernel is \(\gamma_\theta\) times the autocorrelation of
\(\ee^{(1+\theta)v/2}/(1+\ee^v)\). Its transform is obtained by
squaring the modulus of
\(\pi/\sin(\pi((1+\theta)/2-\ii\xi))\) and multiplying by
\(\gamma_\theta\). Fourier inversion on squares of finite sums
gives the positive semidefinite comparison. Entrywise multiplication
by \(UU^*\) preserves it by the tensor product of Gram vectors.

Write \(t_i=\tfrac12\log(2x_i/\eta)\ge0\), where \(x_i\) are
the eigenvalues of \(C_0\), and \(u_i=U^*e_i\).
Since \(2k_{1/2}(2v)=k(v)\), \(Y_{f_+}\) is bounded above by
\(C\eta^{-\beta}\) times the Gram matrix of
\[
 \ee^{-\beta t_i}w_{\exp t_i}\otimes u_i,\qquad
 \sum_i\norm{u_i}^2\le r .
\]
Project the first factors onto \(V_q\) and its orthogonal
complement. The Gram matrix splits into a part of rank at most
\(rq\) and a positive remainder of trace at most
\(Cr\exp(-2\pi\sqrt{\beta q})\) by \eqref{eq:curve}. Consequently
\begin{equation}\label{eq:high}
 s_{rq+j}(Y_{f_+})\lesssim
       \eta^{-\beta}\frac rj\exp(-2\pi\sqrt{\beta q}),\qquad j\ge1 .
\end{equation}
Take \(m'=m-\lceil\sqrt m\rceil\), \(l=\lfloor\beta m'\rfloor\),
\(q=\lfloor\theta m'\rfloor\) and \(j=r(m-l-q)+p\).
Then \(j\ge r\sqrt m\), and both positive exponents in
\eqref{eq:low} and \eqref{eq:high} are \(M+O(1)\).
The singular value inequality for sums yields
\[
 s_{rm+p}(Y_f)\lesssim
   \big(\eta^\theta+\eta^{-\beta}m^{-1/2}\big)\ee^{-M}.
\]
With \(\eta=m^{-1/2}\) this gives the first upper bound.
The factor \(r/j\) comes from choosing the largest remaining
directions of the particular Gram matrix.

\subsection{A positive rank-one lower bound}
Let \(n=m+1,\ \eta=n^{-1/2}\) and put
\begin{equation}\label{eq:V}
 V(t)=\theta(-t)_++\beta t_+,\qquad H=\pi\sqrt{\sigma n},\qquad
 \rho(t)=\frac{2}{\pi^2}(H-V(t))_+.
\end{equation}
This density has mass \(n\). Let \(t_i\) be its midpoint nodes
as in Lemma~\ref{lem:mid}, \(z_i=\ee^{t_i}\) and \(\rho_i=\rho(t_i)\).
Use the positive update
\begin{equation}\label{eq:star0}
 B=\diag(\eta z_i^2),\qquad
 u_i^2=c_0\eta\frac{\min(1,z_i)}{\rho_i},\qquad A=B+uu^* .
\end{equation}
Each node is at least half a unit of mass from either endpoint.
Integrating the linear density from the endpoint on its own side
gives \(\rho_i\ge c>0\). The number of nodes in an interval of
length one is at most one plus the largest density there. Thus
\begin{equation}\label{eq:localsum}
 \sup_v\sum_{t_i\in[v,v+1]}\rho_i^{-1}\le C .
\end{equation}
It follows that \(\sum_i\eta\min(1,z_i)/\rho_i\le C\eta(1+H)\le C\),
so \(c_0>0\) can be chosen with \(\norm u\le1\). Also, for \(s>0\),
\[
 1+\sum_i\frac{u_i^2}{\eta(s+z_i^2)}\lesssim1+s^{-1/2}
\]
by \eqref{eq:localsum} and
\(z_i/(s+z_i^2)=\sech(t_i-\tfrac12\log s)/(2\sqrt s)\).

In \eqref{eq:beta} use the variable \(\eta s\) and invert the
rank-one change. For every column \(\xi\),
\begin{equation}\label{eq:hardy}
 \xi^*Y_f\xi\gtrsim\eta^{\theta-1}
 \int_0^\infty\frac{s^\theta}{1+s^{-1/2}}
 \xabs{\sum_i\frac{\xi_i u_i}{s+z_i^2}}^2\dd s .
\end{equation}
In the right half-plane, with powers positive on the positive
axis, let
\[
 \Phi(z)=\frac{z^{1+\theta}}{\sqrt{1+z}},\qquad
 G(z)=\Phi(z)\sum_i\frac{\xi_i u_i}{z_i^2-z^2},\qquad
 P(z)=\sum_i\frac{\xi_i u_i\Phi(z_i)}{2z_i(z_i-z)} .
\]
By \(s=y^2\) the integral in \eqref{eq:hardy} is comparable to
\(\int_\R\abs{G(\ii y)}^2\dd y\), since \(1+\abs y\asymp\sqrt{1+y^2}\).
On the imaginary axis \(G-P\) is orthogonal to each
\(1/(z_i-z)\). Indeed, close \((G-P)(z)/(z_i+z)\) to the right.
The singularities at the \(z_i\) are removable, the small indentation
at zero gives a vanishing contribution, and at infinity
\(G=O(\abs z^{\theta-3/2})\), \(P=O(\abs z^{-1})\).
The integral of \(\abs G^2\) thus dominates that of \(\abs P^2\).
The inner products of the kernels are \(2\pi/(z_i+z_j)\), whence
\begin{equation}\label{eq:goodgram}
 Y_f\ge c\eta^\theta D_1 K D_1,\qquad
 (D_1)_{ii}=\frac{z_i^{\theta-1/2}}{\sqrt{\rho_i}}
                   \sqrt{\frac{\min(1,z_i)}{1+z_i}} .
\end{equation}

Here \(K\) is the matrix in \eqref{eq:cinv}.
The diagonal entries are comparable to
\(\ee^{-V(t_i)}/\sqrt{\rho_i}\). By \eqref{eq:mid2},
\[
 \log L_i\le H-V(t_i)-\log\rho_i+C,\qquad
 \abs{((D_1KD_1)^{-1})_{ij}}\lesssim
      \ee^{2H}\frac{K_{ij}}{\sqrt{\rho_i\rho_j}} .
\]
The subtraction of \(\log\rho_i\) is essential to the power of
\(m\). Apply the Schur test with weights \(\rho_i^{-1/2}\), using
\(\sup_i\sum_j K_{ij}/\rho_j\le C\) from \eqref{eq:localsum}.
The inverse norm is at most \(C\ee^{2H}\), so the least output
eigenvalue is at least \(c n^{-\theta/2}\ee^{-2H}\).
Taking \(r\) direct copies bounds every \(s_{rm+p}\) from below
as claimed.

\section{A lower bound that counts rational poles}\label{sec:poles}

We next derive an analytic estimate used for both rational
problems. It allows a slowly varying reference function on part
of the logarithmic axis. The error on one input will control that
reference function and the deviation from it.

Let \(R\) be a complex rational function of type \((m,m)\) with
no pole in \((0,\infty)\). Set
\[
 F(w)=\ee^{\theta w}-R(\ee^w),\quad
 \varphi(w)=\pi^{-1/2}\ee^{-w^2},\qquad
 \calK h(v)=\int_\R\abs{h(t)}\ee^{-(t-v)^2/2}\,\dd t .
\]
For each finite nonzero pole \(p\) of \(R\), repeated with
multiplicity, set \(\tau_p=\log\abs p\) and
\(q_p=\Rea\sqrt{-p}/\sqrt{\abs p}\in(0,1]\).
On the plane cut along \([0,\infty)\), use the square root of
\(-z\) with positive real part. Define
\begin{equation}\label{eq:B}
 b_p(z)=\frac{\sqrt{-z}-\sqrt{-p}}
              {\sqrt{-z}+\overline{\sqrt{-p}}},\qquad
 B(z)=\prod_p b_p(z)b_{\bar p}(z),\qquad
 U(v)=\int_\R-\log B(-\ee^t)\,\varphi(t-v)\,\dd t .
\end{equation}
In particular \(0\le B(-\ee^t)\le1\). Pairing each pole with its
conjugate allows arbitrary complex coefficients.

\begin{lem}[A strip estimate]\label{lem:strip}
For every locally absolutely continuous complex function \(l\)
with compact support, including \(l=0\), we have
\begin{equation}\label{eq:strip}
 U\ge0,\qquad\int_\R U(v)\,\dd v\le 2\pi^2m,\qquad
 \ee^{\theta v-U(v)}
 \lesssim\calK(F-l)(v)+\frac{\calK(l')(v)}{1+U(v)} .
\end{equation}
\end{lem}
\begin{proof}
One pole contributes to \(-\log B(-\ee^t)\) the quantity
\[
 2\artanh\big(q_p\sech((t-\tau_p)/2)\big)
 \le 2q_p g(\abs{t-\tau_p}/2)
\]
by convexity of \(\artanh\) on \([0,1)\). This has integral at
most \(2\pi^2 q_p\), and after Gaussian convolution is bounded by
\(C q_p\ee^{-\abs{v-\tau_p}/2}\). For the latter bound split the
kernel at distance one from its integrable logarithmic singularity
and use its exponential tail. Thus
\(U(v)\lesssim\sum_p q_p\ee^{-\abs{v-\tau_p}/2}\).

For \(0<y<\pi,\ z=\ee^{t\pm\ii y}\), one has
\(\Rea\sqrt{-z}=\ee^{t/2}\sin(y/2)\) and
\[
 1-\abs{b_p(z)}^2=
   \frac{4\Rea\sqrt{-z}\,\Rea\sqrt{-p}}
        {\abs{\sqrt{-z}+\overline{\sqrt{-p}}}^2}
 \ge c y q_p\ee^{-\abs{t-\tau_p}/2}.
\]
It follows that
\begin{equation}\label{eq:damp}
 \abs{B(\ee^{t\pm\ii y})}
 \le \exp\big(-c y\,\ee^{-\abs{t-v}/2}U(v)\big).
\end{equation}
On either side of the positive axis the boundary modulus is one.

Move the two real boundary integrals of
\[
 \big(F(w)-l(\Rea w)\big)B(\ee^w)
                      \varphi(w-v\mp\ii\pi)
\]
to heights \(\pm\pi\), respectively. The product \(R B\) is
holomorphic on the cut plane after cancellations.
On bounded rectangles Green's formula applies by absolute
continuity, or by smoothing \(l\) in \(W^{1,1}\). The Gaussian
removes the vertical boundaries at infinity, since for each
fixed rational function the growth at either end of a strip is
at most exponential. The initial integrals are bounded by
\(C\calK(F-l)(v)\). Only \(l\) contributes an area term. Since
\[
 \int_0^\pi\abs{B(\ee^{t\pm\ii y})}\,\dd y
 \lesssim \ee^{\abs{t-v}/2}/(1+U(v))
\]
by \eqref{eq:damp}, the area cost is at most
\(C\calK(l')(v)/(1+U(v))\).
Subtract the shifted integrals, both oriented from left to right.
The two copies of \(R\) and of \(l\) cancel. The difference is
\[
 2\ii\sin(\pi\theta)\int_\R
        \ee^{\theta t}B(-\ee^t)\varphi(t-v)\,\dd t.
\]
Jensen's inequality bounds the integral below by
\(\ee^{\theta v-U(v)}\), proving the lemma.
\end{proof}

Define \(I=[-M/\theta,M/\beta]\), \(p(t)=\ee^{-\dist(t,I)}\).
The next lemma translates two estimates on real data into a
lower bound on an approximation error \(\eps>0\). Recall \(V\)
from \eqref{eq:V}.

\begin{lem}[Two real estimates]\label{lem:gain}
Suppose
\begin{equation}\label{eq:base}
 \int_\R\abs{F(t)}^2\ee^{-2t_+}p(t)\,\dd t\lesssim M\eps^2 .
\end{equation}
Then \(\eps\gtrsim\ee^{-M}\). Let \(1\le b\le M\). Suppose also
that on a closed interval \(K\) obtained by deleting lengths
\(O(\log M)\) at both ends of \([0,M/\beta]\) there is an
absolutely continuous \(l\) such that
\begin{equation}\label{eq:extra}
 \int_K \ee^{-2t}\big(b^2\abs{F(t)-l(t)}^2+
                                  \abs{l'(t)}^2\big)\,\dd t
       \lesssim M\eps^2 .
\end{equation}
Then \(\eps\gtrsim b^\theta\ee^{-M}\).
\end{lem}
\begin{proof}
Apply \eqref{eq:strip} first with \(l=0\). On \(I\) it gives
\[
 \ee^{-V(v)-U(v)}\le G_0(v),\qquad
 \int_I G_0^2\lesssim M\eps^2 ,
\]
since \(\ee^{t_+-v_+}p(t)^{-1/2}\le\ee^{3\abs{t-v}/2}\)
there, so the \(L^2\) convolution bound applies.
For the stronger estimate, multiply \(l\) by a cutoff equal to
one outside the two endpoint strips of width one in \(K\), taper
to zero there, and extend by zero. The interior estimate is
unchanged, and the weighted derivative of the extension has
squared integral \(O(M\eps^2)\) by \eqref{eq:base} and
\eqref{eq:extra}. Delete an additional length \(3\log M\) at
each end of \(K\) to obtain \(J\). On \(J\), applying
\eqref{eq:strip} to the extension and multiplying by \(\ee^{-v}\)
gives
\begin{equation}\label{eq:local}
 \ee^{-\beta v-U(v)}
 \le G_1(v)\left(\frac1b+\frac1{1+U(v)}\right),\qquad
 \int_J G_1^2\lesssim M\eps^2 .
\end{equation}
Indeed, on the interior the two convolutions after weighting
have \(L^2\) norms bounded by \(C\sqrt M\eps/b\) and \(C\sqrt M\eps\).
The remaining part of the first convolution has
\(\abs{t-v}\ge3\log M-1\). The corresponding tail of the kernel
\(\exp(-u^2/2+3\abs u/2)\) has \(L^1\) norm \(O(M^{-2})\),
which absorbs the factor \(b\). This also handles the cutoff strips.

Extend \(G_1\) by zero, take \(G_0,G_1\) nonnegative and set
\(W=\max(1,(G_0+G_1)/\eps)\), \(H=\log(1/\eps)\).
Then \(\int_I\log W\lesssim M\) by Cauchy--Schwarz, and
\begin{equation}\label{eq:charge}
 U+V\ge H-\log W+
 \ind_J\left(\log b-\log\left(1+\frac b{1+U}\right)\right).
\end{equation}
For the first conclusion set \(G_1=0\), omit the last term and use
\[
 \int_I(U+V)\le 2\pi^2 m+M^2/(2\sigma)=M\abs I .
\]
For the second we may assume \(\eps\le b^\theta\ee^{-M}\).
On \(J\), write \(h=M-\beta v\). Where \(h\le2\log M\) the
last logarithm in \eqref{eq:charge} costs \(O(\log^2 M)\) in
the integral. Elsewhere \(U\ge h/2-\log W\) by the first estimate,
so
\[
 \log\left(1+\frac b{1+U}\right)
 \le \log\left(1+\frac{2M}{1+h}\right)+\log(1+\log W).
\]
Indeed \(1+h\le2(1+U)(1+\log W)\).
The integral of the first term is \(O(M)\) by scaling \(h\)
by \(M\), and the second has the same bound.
Integrate \eqref{eq:charge} and use
\(\abs J/\abs I=\theta+O((\log M)/M)\) to get
\(H+\theta\log b\le M+O(1)\).
\end{proof}

\section{Finite positive updates for the rational lower bounds}\label{sec:tests}

All tests for one input must use the same function. We start with
two constructions that permit simultaneous tests within the
positive-update class.

\begin{lem}[A weighted sample]\label{lem:sample}
Given \(\lambda\ge0\), points \(x_i\ge\lambda\) and probability
weights \(p_i\), there is a positive rank-one update of norm at
most one, of order one more than the sample size, such that for
every scalar \(e\),
\begin{equation}\label{eq:sample}
 \sum_i p_i\frac{\abs{e(x_i)-e(\lambda)}^2}
                    {\max(1,x_i-\lambda)^2}
 \le10\norm{e(A)-e(B)}^2 .
\end{equation}
\end{lem}
\begin{proof}
Put \(A=\diag(x_1,\ldots,x_k,\lambda+1/2)\), \(C=A-\lambda I\)
and take \(v_i=\sqrt{p_i}/(3\max(1,x_i-\lambda))\),
\(v_{k+1}=1\). Set \(u=Cv/\sqrt{v^*Cv}\), \(B=A-uu^*\).
Then \(C-uu^*\ge0\) and \(Bv=\lambda v\). In \(v^*(C^2-C)v\)
the sample contributes at most \(1/9\) and the extra coordinate
contributes \(-1/4\), so \(\norm u^2\le1\). Test the difference
on \(v\) and use \(9\norm v^2\le10\).
\end{proof}

\begin{lem}[A rectangular corner]\label{lem:corner}
Let \(C,\Lambda\ge I\), with \(\Lambda\) of order \(k\), and
\(\norm Z,\norm{CZ-Z\Lambda}\le1\).
There exist \(A\ge B\ge0\), with \(A-B\) of rank at most \(k\)
and norm at most one, and two isometries \(E,V_1\) such that
for every scalar \(g\),
\begin{equation}\label{eq:corner}
 E^*(g(A)-g(B))V_1=\delta\big(g(C)Z-Zg(\Lambda)\big),\qquad
 \delta=1/100 .
\end{equation}
\end{lem}
\begin{proof}
Take \(W=\delta Z\), \(T=(I-W^*W)^{1/2}\), \(\alpha=1/3\),
and define
\[
 P=(CW-W\Lambda)/\alpha,\qquad
 Q^*=(\alpha I-P^*W)T^{-1},\quad
 U=\binom PQ,\quad V_1=\binom WT,\quad E=\binom I0 .
\]
Then \(U^*V_1=\alpha I\),
\(\norm P\le3\delta,\ \norm Q\le
(\alpha+3\delta^2)/\sqrt{1-\delta^2}\), and \(\norm U<1/2\).
Set
\[
 A_0=(T\Lambda+\alpha Q)T^{-1},\qquad
 A=C\oplus A_0,\qquad B=A-UU^* .
\]
Direct multiplication gives \(AV_1=V_1\Lambda+\alpha U\) and
\[
 T A_0 T=\Lambda+\alpha^2I-W^*CW .
\]
In particular \(A_0\) is self-adjoint. By \eqref{eq:beta} at
exponent \(1/2\), using the separate kernel bound and the
resolvent identity,
\[
 \norm{C^{1/2}Z-Z\Lambda^{1/2}}
 \le\pi^{-1}\int_0^\infty s^{-1/2}\min(2,1/s)\,\dd s<2 .
\]
Thus \(\norm{C^{1/2}Zv}\le3\norm{\Lambda^{1/2}v}\) and
\(W^*CW\le9\delta^2\Lambda\). It follows that \(A_0\ge I/2\)
and \(B\ge0\). Now \(AE=EC,\ BV_1=V_1\Lambda\) and \(E^*V_1=W\)
give \eqref{eq:corner} by the spectral theorem.
\end{proof}

\subsection{Passing from finite samples to integral estimates}
Fix \(r,m\). Suppose that for every finite input in \(\calD_r^+\)
a function \(g\) in the enlarged class of Theorem~\ref{thm:extended}
achieves error less than \(\eps\).
Write \(e=f-g\). A basic block is Lemma~\ref{lem:sample} with
\(\lambda=0,\ x=\ee^t\), where at least one half of the
probability is devoted to the measure
\[
 \frac{p(t)}{\abs I+2}\,\dd t,\qquad
 I=[-M/\theta,M/\beta],\qquad p(t)=\ee^{-\dist(t,I)} .
\]
Any remaining mass can be placed at specified atoms. We will add
further blocks by direct sums of the appropriate total rank.
Here are the details justifying the use of continuous distributions
in these constructions.

For each nonatomic probability use \(q\) cells of equal probability
and take the midpoint in cumulative mass in each. The number of
distributions is fixed as \(q\) increases and the total order
\(N\) is \(O_{m,r}(q)\). At stage \(q\) choose a single admissible
\(g_q\) for the entire input and put
\[
 F_q(t)=\ee^{\theta t}-g_q(\ee^t)+g_q(0) .
\]
The rational part of \(g_q-g_q(0)\) has a representation
\(P_q/Q_q\) with joint coefficient vector of norm one.
Pass to a subsequence with limit \((P,Q)\). In each nonatomic
distribution at most \(b_N\) cells have exceptional sample values,
so their total probability is \(o(1)\). By a further subsequence
these probabilities are summable in \(q\). Almost every mass
coordinate therefore eventually avoids all exceptional cells.
All distributions used below have continuous inverse cumulative
functions on the open unit interval.

If \(Q\equiv0\), then \(P\ne0\), and on some compact interval
of \(t\) the ordinary values of \(P_q(\ee^t)/Q_q(\ee^t)\) tend
uniformly to infinity in modulus. This contradicts
\eqref{eq:sample} on the basic block. Thus \(Q\ne0\).
At almost every mass coordinate the sampled \(F_q\) converge
to
\[
 F(t)=\ee^{\theta t}-R(\ee^t),\qquad R=P/Q .
\]
Applying Fatou's lemma in the mass coordinate gives
\eqref{eq:base}, since \(\abs I+2\lesssim M\). After cancellation
\(R\) has no pole on \((0,\infty)\) by local square integrability.
The same argument applies to every further sample inequality.
Finitely many specified atoms of positive weight have bounded
values by \eqref{eq:sample}, so their limits can be taken separately.
These limits need not coincide with the ordinary rational values.
This proves the base lower bound \(c\ee^{-M}\) already at input
rank one.

\subsection{Closely spaced tests and the fixed rule}\label{sec:dense}
Let \(K=[4,M/\beta]\), \(N_0=\min(r-1,\lfloor M\abs K\rfloor)\).
When \(N_0\ge\abs K\), put \(s=\abs K/N_0\le1,\ b=1/s\).
Use \(N_0\) more blocks from Lemma~\ref{lem:sample}, with
\[
 v_j=4+(j-1)s,\qquad \lambda_j=\ee^{v_j},\qquad
 t\ \text{uniform on } [v_j,v_j+2s],\quad x=\ee^t .
\]
In the limit the anchor values \(c_j=\lim_q F_q(v_j)\) satisfy
\begin{equation}\label{eq:dense}
 \int_{v_j}^{v_j+2s}\abs{F(t)-c_j}^2\,\dd t
 \lesssim s\eps^2\max(1,\ee^{v_j}s)^2 .
\end{equation}
Indeed, on each interval
\(0\le \ee^t-\ee^{v_j}\le C\ee^{v_j}s\).
For boundedness of the anchor values prior to passage to the
limit, take a smaller closed subinterval avoiding the zeros of
\(Q(\ee^t)\). A fixed positive fraction of the cells there have
bounded ordinary values. Inequality~\eqref{eq:sample} bounds
the anchor, and Fatou's lemma gives \eqref{eq:dense}.

Consecutive sampled intervals overlap in length \(s\), so
\(\abs{c_{j+1}-c_j}\lesssim\eps\max(1,\ee^{v_j}s)\).
Interpolate these values linearly and use a constant on the
last cell. On cells meeting \(K'=[4+\log b,M/\beta]\) one has
\(\ee^{v_j}s\ge\ee^3\). Hence \(\abs{l'(t)}\lesssim\eps\ee^t\)
there. From \eqref{eq:dense} and the neighboring value bound,
the weighted error term in \eqref{eq:extra} on each cell costs
at most \(Cs\eps^2\). Summing proves \eqref{eq:extra} on \(K'\).
This gives the lower bound with \(b\asymp\min(M,r/M)\) when
\(N_0\ge\abs K\). Otherwise \(r/M=O(1)\) and the basic block
suffices for this term.

For the fixed problem, take \(N_0=\lfloor M\abs K\rfloor\)
regardless of \(r\). Every constituent block is an allowed
rank-one input on which the \emph{same} function must work.
The maximum of the errors of these separate tests is the norm
on their direct sum. This argument uses the fixed choice of \(g\)
even if the sum has rank above \(r\). Lemma~\ref{lem:rules}
allows any universally rank-bounded scalar rule in these tests.
With \(b\asymp M\) this proves the asserted fixed lower bounds.

\section{A logarithmic loss from separated scales}\label{sec:log}

To prove the remaining lower bound we use a different input.
A rectangular corner couples many separated scales to a single
vector. Its upper and lower triangular parts contribute differently
to the estimates.

Set \(d=4,\ D_*=M/\beta\) and
\[
 n=\min\{\lfloor(r-1)/2\rfloor,\lfloor(D_*-d)/8\rfloor\}.
\]
For \(n<2\) the basic block suffices. Otherwise divide
\([d,D_*]\) into \(n\) equal intervals of length \(w=(D_*-d)/n\ge8\)
and centers \(t_j\), \(1\le j\le n\). Enlarge each by one at
both ends, giving intervals \(I_j\). On each \(I_j\) use points
\(t_{jl}\) with probability weights \(p_{jl}\), tending to the
uniform distribution as above. Use \(2n\) column indices
\(1-n\le i\le n\), with \(u_i=t_i\) for \(i>0\) and \(u_i=0\)
for \(i\le0\). Set
\[
 C=\diag(\ee^{t_{jl}}),\quad \Lambda=\diag(\ee^{u_i}),\qquad
 H_{ji}=\begin{cases}1/(j-i),&i\ne j,\\0,&i=j.\end{cases}
\]
For a fixed small \(\gamma>0\) let
\[
 Z_{jl,i}=\frac{\gamma\sqrt{p_{jl}}H_{ji}}
                     {\ee^{t_{jl}}-\ee^{u_i}}\quad (i\ne j),
 \qquad Z_{jl,j}=0 .
\]
The norm of \(H\) is at most \(\pi\) by restriction of the
discrete Hilbert transform. Indeed the Fourier series
\(\sum_{k\ne0}\ee^{\ii kx}/k=\ii(\pi-x)\) for \(0<x<2\pi\)
is its bounded multiplier. Expanding each row along a unit
vector of square roots of probabilities gives
\(\norm{CZ-Z\Lambda}\le\pi\gamma\).
For \(i\ne j\) the logarithms are at distance at least three,
and
\[
 \norm Z_{\rm F}^2
 \lesssim\gamma^2\sum_{j=1}^n\ee^{-2(d+(j-1)w-1)}
                             \sum_{i\ne j}(j-i)^{-2}
 \lesssim\gamma^2 .
\]
We can apply Lemma~\ref{lem:corner}. Take the direct sum of
this positive update with the basic block, whose probability
now assigns one half to the continuous measure, one quarter
to \(t=0\), and one quarter equally to the \(t_i\), \(i>0\).
The total rank is at most \(2n+1\le r\).

After taking the subsequence in Section~\ref{sec:tests}, put
\(h(t)=\ee^{-t}F(t)\) and use \(c_i=\lim_q\ee^{-u_i}F_q(u_i)\)
at the column atoms, with common value \(c_0\) for \(i\le0\).
Then
\[
 \abs{c_0}^2\lesssim\eps^2,\qquad
 \sum_{i=1}^n\abs{c_i}^2\lesssim n\eps^2,\qquad
 \sum_j\int_{I_j}\abs{h(t)}^2\dd t\lesssim M\eps^2 .
\]
The last estimate follows from \eqref{eq:base}, since overlap
is bounded and the intervals extend past the end of \(I\) by
at most one. Apply \eqref{eq:corner} to \(e=f-g_q\) and test
on the column vector with all entries \(1/\sqrt{2n}\).
The constant \(g_q(0)\) cancels in every difference. Passing to
the limit by Fatou gives
\begin{equation}\label{eq:flat}
 \sum_j\int_{I_j}\abs{S_j(t)}^2\dd t\lesssim M\eps^2,\qquad
 S_j(t)=\sum_{i\ne j}
   H_{ji}\frac{\ee^t h(t)-\ee^{u_i}c_i}{\ee^t-\ee^{u_i}} .
\end{equation}
Indeed the vector test bounds the sum of the averages by
\(C n\eps^2\), and \(n(w+2)\lesssim M\).

For the columns at \(u_i=0\) keep the divided difference exact.
Define
\[
 L_j=\sum_{i<j}\frac1{j-i},\qquad
 d_j(t)=\frac{1}{\ee^t-1}\sum_{i\le0}\frac1{j-i},\qquad
 b_j(t)=\frac{\sum_{i>j}c_i/(i-j)+d_j(t)c_0}{L_j+d_j(t)} .
\]
The sums run over the specified column indices. Then
\begin{equation}\label{eq:flat-exact}
 S_j(t)=(L_j+d_j(t))(h(t)-b_j(t))+\mathcal E_j(t),
\end{equation}
where
\[
 \abs{\mathcal E_j(t)}
 \lesssim\sum_{\substack{1\le i\le n\\i\ne j}}
 \frac{\ee^{-\abs{t-t_i}}}{\abs{j-i}}
                         (\abs{h(t)}+\abs{c_i}) .
\]
For \(1\le i<j\) subtract \(h(t)\) from the divided difference,
and for \(i>j\) subtract \(c_i\). This gives the bound as well
as the signs in \eqref{eq:flat-exact}. The repeated columns
at zero account for \(d_j\). In particular the first interval
has no error term multiplied by their full harmonic sum.

Since \(\abs{t-t_i}\ge(\abs{i-j}-1/2)w-1\) on \(I_j\), the
coefficient sequence of the error is bounded by a summable
exponential in \(\abs{i-j}\). The \(\ell^2\) convolution inequality
and the preceding bounds on \(c_i,h\) give
\(\sum_j\int_{I_j}\abs{\mathcal E_j}^2\lesssim M\eps^2\).
Write \(b=\log(2+n)\). Using \(L_j\asymp b\) for every row,
\eqref{eq:flat} gives
\[
 \sum_j\int_{I_j}\abs{h-b_j}^2\lesssim M\eps^2/b^2 .
\]
Also
\[
 \sum_j(w+2)\sup_{I_j}
           \big(\abs{b_j}^2+\abs{b_j'}^2\big)\lesssim M\eps^2 .
\]
Indeed the sequence \(1/i,\ 1\le i\le n\), has \(\ell^1\) norm
\(O(b)\), while \(\abs{d_j}+\abs{d_j'}\lesssim b\) on \(I_j\).
The denominator is bounded below by \(c b\).
Join neighboring \(b_j\)'s by a linear partition of unity on
the length-two overlaps, keeping the sole available function
elsewhere. For the resulting function \(b_*\), put
\(l(t)=\ee^t b_*(t)\). The last two estimates prove
\eqref{eq:extra} on \([4,D_*]\), since
\(\ee^{-t}l'=b_*+b_*'\) almost everywhere.

Lemma~\ref{lem:gain} now gives the lower bound with
\(b\asymp\log(2+\min(r,M))\). Together the three tests give
the maximum of
\[
 1,\qquad \log(2+\min(r,M)),\qquad \min(M,r/M)
\]
raised to power \(\theta\) times \(\ee^{-M}\), up to constants.
This maximum is comparable to \(a_{r,m}\), using
\(\log(2+r)\le 2\log(2+M)\) for \(r\le M^2\).
Taking \(\eps\) down to the supremum of the infima proves the
adaptive lower bound, also with the allowed exceptional values.
The examples have \(\norm D_1\le r\), so the trace norm version
follows on the lower side. Lemma~\ref{lem:rules} allows
\(b_N=2m+1\) for the universally rank-bounded rules.

\section{The measure for a positive rational approximation}\label{sec:measure}

We construct the two rational upper bounds together. Use either
one of the following choices.
\begin{enumerate}
\item If \(\norm D_1\le r\le M^2\), take \(a=a_{r,m}\) and the
measure below. For large \(M\) one has
\(1\le a\le M,\ a\ge r/M,\ a\ge\log(2+r)\).
\item For a fixed formula at arbitrary rank take \(a=M\) and
the zero measure. This also proves the adaptive bound for
\(r>M^2\).
\end{enumerate}
Factor \(D=UV^*\) by splitting its singular values evenly, so
\(\norm U,\norm V\le1\) and
\(\norm U_{\rm F}^2=\norm V_{\rm F}^2=\norm D_1\).
In the first case put
\begin{equation}\label{eq:mu}
 \mu=\frac1a\sum_{\lambda>0}
   \left(\norm{E_A(\lambda)U}_{\rm F}^2+
         \norm{E_B(\lambda)V}_{\rm F}^2\right)\delta_{\log\lambda}.
\end{equation}
Here \(E_A,E_B\) are the spectral projections and the sum is
over the union of the positive spectra. Then \(\norm\mu\le2M\),
where \(\norm\mu\) is the mass. Zero eigenvalues are treated
separately.

Write \(L=M-K_\theta,\ T=\log a\), with \(K_\theta\) fixed later.
To avoid confusion with the matrix \(V\), denote the piecewise
linear function in \eqref{eq:V} by \(V_0\). Set
\begin{equation}\label{eq:phasevar}
 h(x)=L-V_0(x-T),\qquad I_0=\{x:h(x)\ge H_0\},\qquad
 \delta(x)=1/h(x)\quad(x\in I_0).
\end{equation}
We will choose a sufficiently large absolute constant \(H_0\ge100\)
before \(K_\theta\). The parameter \(M\) will be large compared
with both. For \(\Ima z>0\), define
\[
 G(z)=1+\ii\int\frac{\dd\mu(u)}{z-u},\qquad
 C_g(z)=\int\frac{g(u)}{z-u}\,\dd\mu(u),\qquad
 p(x)=\log\abs{G(x+\ii\delta(x))}.
\]
Since \(\Rea G\ge1\), \(p\ge0\).

\begin{lem}[Cauchy transforms on a graph]\label{lem:energy}
For any vector-valued \(g\) on the support of \(\mu\),
\begin{equation}\label{eq:energy}
 \int_{I_0}p(x)\,\dd x\lesssim\norm\mu,\qquad
 \int_{I_0}\frac{\norm{C_g(x+\ii\delta(x))}^2}
             {\abs{G(x+\ii\delta(x))}^2}\,\dd x
          \lesssim\int\norm g^2\dd\mu .
\end{equation}
\end{lem}
\begin{proof}
First use a horizontal line at height \(\eta>0\). The logarithm
of \(G\) with limit zero at infinity satisfies
\(\log G(z)=\ii\norm\mu/z+O_\mu(\abs z^{-2})\).
Closing in the upper half-plane and taking real parts gives
\[
 \int_\R\log\abs{G(x+\ii\eta)}\,\dd x=\pi\norm\mu .
\]
For scalar \(g\) let \(S=\diag(u)\), \(v_u=\sqrt{\mu(\{u\})}\),
\(b_u=v_u g(u)\), with indices in the support.
The rank-one inverse formula gives
\[
 C_g(z)/G(z)=v^*(z-S+\ii vv^*)^{-1}b .
\]
For \(b(t)=\exp((-\ii S-vv^*)t)b\) the derivative of its squared
norm is \(-2\abs{v^*b(t)}^2\). The last resolvent expression is
\(-\ii\int_0^\infty\ee^{\ii zt}v^*b(t)\,\dd t\).
By Plancherel its squared integral on the line is at most
\(\pi\norm b^2\). Sum over coordinates for vector \(g\).

Take \(\eta=1/(2L)\). The nonnegative harmonic function
\(\log\abs G\) above this line is its Poisson integral, and
\(\norm{C_g/G}^2\) is bounded above by the corresponding Poisson
integral. The functions are regular there and decay at infinity.
For \(d_x=\delta(x)-\eta\) we have
\[
 \sup_t\int_{I_0}\frac{d_x}{(x-t)^2+d_x^2}\,\dd x\le C .
\]
Indeed \(\delta(x)/2\le d_x\le\delta(x)\), and for
\(\abs{x-t}\le1\) these heights are comparable to one another
because \(h\) is \(1\)-Lipschitz and at least \(H_0\).
On the rest use \(\abs{x-t}^{-2}\). Interchanging integrals
proves \eqref{eq:energy}.
\end{proof}

\section{A phase adapted to the measure}\label{sec:phase}

We need an analytic function of modulus one on the real axis.
Its real phase will put nodes near the singularities of the
integrand. On a curve just below height \(\pi\) it will provide
a factor \(\exp(-2p(x))\) to match \eqref{eq:energy}.
We also need a continuation above that height for the scalar
and separated-spectrum estimates.

\subsection{A change of variable}
Use the real branch on the real axis in
\begin{equation}\label{eq:s}
 P(z)=\beta z+10\log(1+\ee^{-z/10}),\qquad
 s(z)=\frac1{2\pi^2}\int_T^z(L-P(w-T))\,\dd w .
\end{equation}
When \(\abs y\le2\pi+1\),
\[
 V_0(x)\le\Rea P(x+\ii y)\le V_0(x)+10\log2,\qquad
 \abs{P'(x+\ii y)}\le1 .
\]
For the first estimate factor out the larger exponential in
the logarithm and use \(\cos(y/10)\ge0\).
For the second, \(P'=\beta-1/(1+\ee^{z/10})\), and the reciprocal
lies in the disk with center and radius \(1/2\). For \(x\in I_0\)
and the same heights,
\begin{equation}\label{eq:sbound}
 \Rea s'(x+\ii y)\asymp h(x),\qquad
 \abs{s''(x+\ii y)}\le1/(2\pi^2),\qquad
 \abs{\Rea s(x+\ii y)-s(x)}\le y^2/(4\pi^2).
\end{equation}
The constants here are absolute for \(H_0\ge100\). Concavity
of \(h\) on \(I_0\) gives
\begin{equation}\label{eq:coordinate}
 \abs{s(x)-s(t)}\ge c\abs{x-t}(h(x)+h(t)),\qquad x,t\in I_0.
\end{equation}

Let \([A_0,B_0]=s(I_0)\), \(d=B_0-A_0\asymp L^2\).
Define \(\ell(s(x))=p(x)\) and extend by reflection at the ends
and period \(D_0=2d\). Write \(\rho\) for shorter arc length on
this circle. We claim
\begin{equation}\label{eq:moderate}
 \exp(\ell(v)-\ell(w))\le C(1+\rho(v,w))^2.
\end{equation}
Folding back to the original interval contracts distance. For
\(z_1=x+\ii/h(x)\), \(z_2=t+\ii/h(t)\), the half-plane
Schwarz--Pick inequality gives
\[
 \frac{\abs{G(z_1)}}{\abs{G(z_2)}}\le\frac{1+\lambda}{1-\lambda}
 \le\frac{\abs{z_1-\bar z_2}^2}{\Ima z_1\,\Ima z_2},\qquad
 \lambda=\frac{\abs{z_1-z_2}}{\abs{z_1-\bar z_2}} .
\]
Indeed \(\abs{G(z_1)-G(z_2)}\le
\lambda\abs{G(z_1)+\overline{G(z_2)}}\).
The final fraction is
\((x-t)^2h(x)h(t)+2+h(x)/h(t)+h(t)/h(x)\).
The ratios are at most \(1+\abs{x-t}\), proving
\eqref{eq:moderate} by \eqref{eq:coordinate}.

\subsection{An analytic factor}
Set \(N=\lfloor D_0/(24\pi)\rfloor\) and normalize
\[
 K(v)=c_N\left(\frac{\sin(\pi Nv/D_0)}
                     {N\sin(\pi v/D_0)}\right)^{12},\qquad
 \int_0^{D_0}K(v)\,\dd v=1 .
\]
For large \(L\), \(N/D_0\) is bounded away from zero. The sine
bounds on a shorter arc give \(K(v)\lesssim(1+\rho(v,0))^{-12}\)
and \(K(v)\ge c\) at distance at most one. These bounds also
show that the integral before normalization is comparable to one.
By \eqref{eq:moderate}, integrating over the circle with arc
length measure,
\[
 W=K*\ee^{-4\ell},\qquad 0<W\le1,\qquad W\asymp\ee^{-4\ell}.
\]
For the upper bound the fourth power costs at most
\(C(1+\rho)^8\), and the lower bound follows by integrating
within unit distance.

The trigonometric polynomial \(W\) has degree at most \(6(N-1)\).
By the scalar Fej\'er--Riesz factorization \cite{DR} we can write
\[
 U_0(v)=P_0(\ee^{-2\pi\ii v/D_0}),\qquad
 \abs{U_0(v)}^2=W(v)\quad(v\in\R),
\]
with \(P_0\) of at most that degree and zero-free in the closed
unit disk. This follows also by pairing the roots of the Laurent
polynomial in reciprocal conjugate pairs and taking the outside
root in each pair, then normalizing by a constant. Strict positivity
excludes roots on the circle.
Use the positive square root in the constant case.
The function \(U_0\) is zero-free and bounded by one in the closed
lower half-plane. Above the line the polynomial growth bound gives
\begin{equation}\label{eq:growth}
 \abs{U_0(v+\ii\tau)}\le\ee^\tau,\qquad v\in\R,\ \tau\ge0 ,
\end{equation}
since \(2\pi\deg P_0/D_0\le1\). The function \(-\log\abs{U_0}\)
in the lower half-plane is the Poisson extension of
\(2\ell+O(1)\). For each fixed polynomial it is bounded there,
so this extension is unique.

\subsection{Two depths in the lower half-plane}
By \eqref{eq:moderate},
\(\abs{\ell(v)-\ell(w)}\le C+2\log(1+\abs{v-w})\).
The Poisson average of this bound at bounded depth and bounded
horizontal displacement is \(O(1)\). Since
\(s(x-\ii\delta(x))\) is in the lower half-plane within bounded
distance of \(s(x)\), we have
\begin{equation}\label{eq:shallow}
 \abs{U_0(s(x-\ii\delta(x)))}\le C\ee^{-2p(x)} .
\end{equation}

For the second depth let
\[
 J(z)=\int_{I_0}\frac{p(t)}{1+((z-t)/10)^2}\,\dd t .
\]
On \(\abs y\le\pi+1\) one has
\(\Rea J(x+\ii y)\ge cJ(x)\), \(\abs{J(x+\ii y)}\le C J(x)\)
by the real and imaginary parts of the denominator, and
\(\int_\R J(x)\,\dd x\lesssim M\) by \eqref{eq:energy}.
If \(w=\xi-\ii\tau,\ \xi=s(x)+O(1),\ \tau\asymp h(x)\), then
\begin{equation}\label{eq:deep}
 -\log\abs{U_0(w)}\lesssim1+J(x),\qquad
 \abs{U_0'(w)/U_0(w)}\lesssim(1+J(x))/h(x).
\end{equation}
For the first estimate fold the Poisson integral back to
\([A_0,B_0]\). Its kernel is at most
\(C h(x)/((v-s(x))^2+h(x)^2)\).
Indeed each reflected preimage of \(v\) has distance from \(s(x)\)
at least \(\abs{v-s(x)}\). The bounded shift of the center changes
the bound by a constant factor. Apart from the nearest few images
the sum is \(O(h(x)/d^2)\) by summing inverse squares, absorbed
in the stated bound. Changing variables \(v=s(t)\) now uses
\[
 \frac{h(x)h(t)}{(s(t)-s(x))^2+h(x)^2}
   \le \frac{C}{1+(x-t)^2}.
\]
For distances at most one use comparability of \(h\), and elsewhere
use \eqref{eq:coordinate}. This proves the first estimate in
\eqref{eq:deep}. Apply the half-plane Schwarz--Pick derivative
bound to the analytic function \(-\log U_0\), whose real part
is nonnegative, to get the second. A constant factor satisfies
the same estimates directly.

\subsection{The real nodes}
Write \(U_*(w)=\overline{U_0(\bar w)}\). With a large absolute
constant \(\kappa\) define
\begin{equation}\label{eq:q}
 q(z)=\exp\left(2\pi\ii s(z)+\ii\kappa\int_T^z J(w)\,\dd w\right)
                \frac{U_0(s(z-\ii\pi))}{U_*(s(z+\ii\pi))}.
\end{equation}
For \(x\in I_0,\ 0\le y\le\pi+1\), \(z=x+\ii y\), the denominator
does not vanish, since \(\Ima s(z+\ii\pi)>0\).
The real boundary has \(\abs{q(x)}=1\), so take a continuous
phase \(q(x)=\ee^{2\pi\ii\psi(x)}\).

\begin{lem}\label{lem:q}
One can choose \(\kappa\), then \(H_0\), so that
\begin{align}
 -\partial_y\log\abs{q(x+\ii y)}&\ge c(h(x)+J(x)),&
 \abs{q'/q}&\le C(h(x)+J(x))\quad(0\le y\le\pi/2),
 \label{eq:vertical}\\
 \psi'(x)&=s'(x)+O(1+J(x)),&
 \psi'(x)&\ge c(h(x)+J(x)).
 \label{eq:psi}
\end{align}
For \(\pi/2\le y\le\pi+1\) one has \(\abs{q(x+\ii y)}\le1/2\).
In addition,
\begin{align}
 \abs{q(x+\ii y)}&\lesssim
 \ee^{-h(x)-c(y-\pi)_+ h(x)}
     &&(\pi-\delta(x)\le y\le\pi+1),\label{eq:lift}\\
 \abs{q(x+\ii(\pi-\delta(x)))}&\lesssim
                  \ee^{-h(x)-2p(x)}. \label{eq:peak}
\end{align}
\end{lem}
\begin{proof}
For \(0\le y\le\pi/2\) both factors in the quotient, after
reflection of the denominator, are at depths comparable to
\(h(x)\), with bounded horizontal shifts by \eqref{eq:sbound}.
Their logarithmic derivatives in \(z\) are \(O(1+J(x))\)
by \eqref{eq:deep} and the chain rule.
The exponential in \eqref{eq:q} contributes
\(-2\pi\Rea s'-\kappa\Rea J\) to \(\partial_y\log\abs q\).
Take \(\kappa\) large enough to absorb the \(J(x)\) term and
then \(H_0\) large to absorb the constant. This gives
\eqref{eq:vertical} and \eqref{eq:psi}, using the
Cauchy--Riemann equations at the real boundary.

For \(\pi/2\le y\le\pi+1\), the reciprocal of the denominator
has log modulus at most \(C(1+J(x))\) by \eqref{eq:deep}.
The numerator is bounded by one up to \(y=\pi\). Above that
height \eqref{eq:growth} bounds its log modulus by
\((y-\pi)h(x)/(2\pi^2)\), since
\(\Rea s'(x+\ii v)\le h(x)/(2\pi^2)\).
The two exponential factors contribute at most
\[
 -yh(x)/\pi+C-c\kappa y J(x)
\]
to the log modulus. The same choices, enlarged if needed,
give \(\abs q\le1/2\) and \eqref{eq:lift}, using
\(\delta(x)h(x)=1\). In the last estimate use \eqref{eq:shallow}
for the numerator at \(y=\pi-\delta(x)\).
\end{proof}

Choose \(\ell_0,b\) within one unit of the left and right
endpoints of \(I_0\), respectively, from the inside, so that
\(\psi(\ell_0),\psi(b)\) are half-integers. This is possible
by \eqref{eq:psi} and the choice of \(H_0\).
Thus \(H_0\le h(\ell_0),h(b)\le H_0+1\).
For each integer \(j\) strictly between the half-integers let
\(x_j\) be the unique solution of \(\psi(x_j)=j\).
The count is
\begin{equation}\label{eq:count}
 \begin{aligned}
 n=\psi(b)-\psi(\ell_0)
 &\le\int_{I_0}\frac{h(x)}{2\pi^2}\,\dd x
      +C\int_{I_0}(1+J(x))\,\dd x\\
 &\le \frac{L^2}{4\pi^2\sigma}+C_\theta M\le m .
 \end{aligned}
\end{equation}
Indeed the constant before \(M\) is independent of \(K_\theta\)
when \(M\ge2K_\theta\), since \(\abs{I_0}\le M/\sigma\) and
\(\int J\lesssim M\). Choose \(K_\theta\) large enough and
then take \(M\) sufficiently large.

The approximant is
\begin{equation}\label{eq:formula}
 R(x)=\sum_j \frac{\gamma_\theta\ee^{\theta x_j}}{\psi'(x_j)}
                       \frac{x}{x+\ee^{x_j}} .
\end{equation}
Its weights are positive and it has at most \(m\) terms. With
\(\mu=0\) the factors \(G,U_0\) are one and \(J=0\), so the
function depends only on \(m,\theta\), with a prescribed choice
of the two half-integers, for instance the outermost ones.

\section{The contour formula and a scalar estimate}\label{sec:contour}

Put \(S_z(C)=\ee^z(C+\ee^z I)^{-1}\). We use
\begin{equation}\label{eq:integrands}
 \begin{aligned}
 F_\lambda(z)&=\gamma_\theta\ee^{\theta z}
                  \lambda/(\lambda+\ee^z),\\
 F_D(z)&=F_A(z)X-XF_B(z)
       =\gamma_\theta\ee^{-\beta z} S_z(A)D S_z(B).
 \end{aligned}
\end{equation}
Here the matrix subscripts in \(F_A,F_B\) mean spectral calculus
in \(\lambda\). The real integrals equal \(\lambda^\theta\) and
\(Y_f\) by \eqref{eq:beta}. The sums of \(F(x_j)/\psi'(x_j)\)
are \(R(\lambda)\) and \(Y_R\), respectively.

Let \(Q=q/(1-q)\), \(z(x)=x+\ii(\pi-\delta(x))\).
Use the upper path \(\Gamma_+\) from \(b\) to \(z(b)\),
along this graph to \(z(\ell_0)\), and down to \(\ell_0\).
Take the reflected path with reversed orientation for \(\Gamma_-\).
For either integrand \(F\) in \eqref{eq:integrands},
\begin{equation}\label{eq:contour}
 \sum_j\frac{F(x_j)}{\psi'(x_j)}-\int_{\ell_0}^b F(x)\,\dd x
 =-\int_{\Gamma_+}F(z)Q(z)\,\dd z
   +\int_{\Gamma_-}F(z)\overline{Q(\bar z)}\,\dd z .
\end{equation}
In fact, on the real line \(-Q=1+\overline Q\) away from the
nodes. The upper function \(-Q(z)\) and the lower function
\(1+\overline{Q(\bar z)}\) therefore join meromorphically,
with residues \(1/(2\pi\ii\psi'(x_j))\) at \(x_j\).
There are no other poles by Lemma~\ref{lem:q}. Integration on
the positive boundary gives \eqref{eq:contour}, since the integral
of \(F\) on \(\Gamma_-\) equals that on the real segment.

On the two vertical parts of \(\Gamma_+\), \(Q\) is bounded.
For \(0\le y\le c_1/(h(x)+J(x))\) use \(q(x)=-1\) and the
logarithmic derivative bound in \eqref{eq:vertical} to get
\(\abs{q(x+\ii y)+1}\le1/2\) for small \(c_1\). Above this
range the modulus of \(q\) is uniformly below one.
The heights of the original vertical segments are at most
\(\pi-1/(H_0+1)\), so their resolvent factors are bounded.
On the graph, \(\abs{\dd z}\le2\abs{\dd x}\).
Estimates \eqref{eq:lift}--\eqref{eq:peak} hold also for \(Q\)
in place of \(q\). In particular a segment moved up to height
\(\pi+1\) gains a factor \(\ee^{-c h(x)}\), with
\[
 \int_{I_0}\ee^{-c h(x)}\,\dd x\le C_\theta .
\]
The two vertical connectors from the graph to this height are
bounded in length. On any real interval at distance at least one
from the logarithms of the positive eigenvalues in use, the
deformation crosses no poles, and the resolvent factors stay
bounded. The lower path has the reflected estimates.

\begin{lem}[Scalar envelope]\label{lem:scalar}
For \(e(x)=x^\theta-R(x)\),
\begin{equation}\label{eq:scalar}
 \abs{e(\lambda)}\lesssim
       \ee^{-L}a^\theta\max(1,\lambda/a),\qquad \lambda\ge0 .
\end{equation}
\end{lem}
\begin{proof}
Both functions vanish at zero. For \(\lambda>0\) write \(u=\log\lambda\).
The two real tails cost \(C(\ee^{\theta\ell_0}+\lambda\ee^{-\beta b})\)
by the two bounds \(1,\lambda\ee^{-x}\) for the scalar fraction.
The original vertical segments have the same estimate, which
suffices by the bounds for \(h\) at the endpoints.

For \(\ell_0+1\le u\le b-1\), raise the graph to \(\pi+1\).
The possible residue at \(u+\ii\pi\) contributes at most
\(C\ee^{\theta u-h(u)}\). On the raised curve the absolute value
of the fraction is bounded by \(C\min(1,\lambda\ee^{-x})\).
Use
\[
 \ee^{\theta x-h(x)}=\ee^{-L}a^\theta\max(1,\ee^x/a),\qquad
 \max(1,\ee^x/a)\min(1,\lambda\ee^{-x})\le\max(1,\lambda/a)
\]
and integrate the extra factor \(\ee^{-c h(x)}\). The two
connectors are separated from \(u\) and have bounded length,
giving \eqref{eq:scalar}. If \(u<\ell_0+1\), leave the first
three units of the graph unchanged. On these units
\(h\le H_0+4\), so the distance from height \(\pi\) is bounded
below. Raise the rest, which is at distance at least two from \(u\).
For \(u>b-1\) keep the last three units instead. Reflection gives
the estimates on the lower path.
\end{proof}

\section{From scalar estimates to matrices}\label{sec:blocks}

Set \(E=\ee^{-L}a^\theta\), so that \(E/a=\ee^{-L}a^{-\beta}\).
We prove \(\norm{Y_e}\lesssim E\).
The block with both spectra in \([0,a)\) follows immediately
from Lemma~\ref{lem:scalar} and \(\norm X\le1\).
Divide the positive spectra into blocks with
\(\log\lambda\in[T+j,T+j+1)\), \(j\in\Z\), on both sides.
Call an index high if \(j\ge0\).

\subsection{Neighboring blocks}
First take indices \(j,k\) with \(\abs{j-k}\le2\) and at least
one high. In \eqref{eq:contour} use the corresponding block of
\(F_D\). The two real tails cost
\(C(\ee^{\theta\ell_0}+\ee^{-\beta b})\lesssim E\),
by the two expressions in \eqref{eq:integrands} and
\(\norm X,\norm D\le1\). The original vertical segments satisfy
the same bound.

Let \(J_0\) be the interval spanning the two logarithmic blocks,
enlarged by one at both ends and intersected with \([\ell_0,b]\).
Its length is at most five. On the remaining at most two intervals
we can raise the curve to \(\pi+1\).
The precise identity for the second expression in \eqref{eq:integrands}
is
\begin{equation}\label{eq:correction}
 \ee^{-\beta x-h(x)}=(E/a)\max(1,\ee^{T-x}).
\end{equation}
For \(x\le T-\log2\), the high side has spectrum at least \(a\),
hence at every height
\[
 \norm{S_{x+\ii y}(C_{\rm high})}\le\frac{\ee^x}{a-\ee^x}
                                  \le2\ee^{x-T}.
\]
This cancels the growing factor in \eqref{eq:correction}.
For \(x>T-\log2\) the factor is at most two. Both resolvents are
bounded off \(J_0\), also on the new vertical connectors there.
By \eqref{eq:lift} and the integrable gain on the raised segments,
the total cost outside \(J_0\) on the graph is \(O(E/a)\).

On \(J_0\) one has \(x\ge T-3\). Keep the original curve and
use \eqref{eq:peak}. It remains to show for every unit vector \(v\)
in the left block that
\begin{equation}\label{eq:localmatrix}
 \int_{J_0}\ee^{-2p(x)}
    \norm{U^*S_{z(x)}(A)^*v}^2\,\dd x\lesssim a ,
\end{equation}
and the corresponding bound for \(V^*S_{z(x)}(B)\) on the right.
Indeed the two square integrals, by Cauchy--Schwarz applied
after testing \(F_D\) on unit vectors, give a factor \(a\)
against \(E/a\).

For the input-dependent measure \eqref{eq:mu}, write
\(\lambda=\ee^u\). Uniformly for the logarithms in the left block
and \(x\in J_0\),
\[
 \overline{S_{z(x)}(\lambda)}
 =\frac1{1-\ee^{u-x-\ii\delta(x)}}
 =\frac1{x-u+\ii\delta(x)}+O(1).
\]
The remainder after application of \(U^*\) has norm \(O(1)\)
by spectral calculus. The principal term is \(C_g(x+\ii\delta(x))\)
with
\[
 g(u)\mu(\{u\})=U^*E_A(\ee^u)v,\qquad
 \int\norm g^2\dd\mu
 \le a\sum_u\norm{E_A(\ee^u)v}^2\le a .
\]
At a point of zero mass the right side in the definition vanishes.
Use \(\norm{U^*E_A(\ee^u)}\le\norm{E_A(\ee^u)U}_{\rm F}\)
for the inequality.
Lemma~\ref{lem:energy} proves \eqref{eq:localmatrix}.
On the right or the lower path, conjugate vector coordinates
when the pole has the opposite sign.

For the fixed formula \(\mu=0\), \(a=M\), and \(p=0\).
By the same scalar expansion the integral of
\(\abs{S_{z(x)}(\lambda)}^2\) on \(J_0\) is \(O(L)\), since
\(\delta(x)\ge1/L\) and
\(\int_\R ((x-u)^2+L^{-2})^{-1}\dd x=\pi L\).
Apply the spectral theorem and \(\norm U,\norm V\le1\).
This finishes the neighboring block estimate in both cases.
For each fixed index difference the blocks act between pairwise
orthogonal subspaces on either side. The norm is their maximum,
so summing five such bands costs at most a constant.

\subsection{Separated high blocks}
Suppose \(j\ge k+3,\ k\ge0\). For left and right eigenvalues
\(x,y\) in these blocks one has \(y/x\le\ee^{1+k-j}\).
In the two spectral bases,
\begin{equation}\label{eq:series}
 (Y_e)_{xy}=
 \left(\frac{e(x)}x+\sum_{l\ge1}
       \left(\frac{e(x)}x-\frac{e(y)}y\right)(y/x)^l\right)D_{xy}.
\end{equation}
By \eqref{eq:scalar} both coefficients are \(O(E/a)\).
Each positive power separates into left and right multipliers,
with product of norms at most \(\ee^{l(1+k-j)}\).
Sum the geometric series, then sum over index differences using
orthogonality within each band. The sum costs \(O(E/a)\).

For the leading term we need a triangular truncation of \(D\).
We give the estimate, in the spirit of the classical triangular
projection \cite{KP}. For \(\nu=\norm D_1\),
\begin{equation}\label{eq:triangle}
 \left\|\sum_{j\ge k+3,\ k\ge0} E_j D F_k\right\|
               \lesssim\log(2+\nu),
\end{equation}
where \(E_j,F_k\) are the spectral block projections.
Removing the two closest strictly lower bands costs at most two.
Assign index \(j\) mass
\(\norm{E_j U}_{\rm F}^2+\norm{F_j V}_{\rm F}^2\).
The total is at most \(2\nu\). Give each index of mass greater
than one its own group. Between those indices collect consecutive
terms, starting a new group as soon as the current mass reaches
one. Keep also the final partial group of each run. There are
\(O(1+\nu)\) groups. In any nonsingleton group the mass is at
most two. The Frobenius norm of its triangular part is at most
\(\norm{E_{\rm group}U}_{\rm F}\norm{F_{\rm group}V}_{\rm F}\le1\),
and a singleton contributes zero to the strictly lower part
within the group. The sum over different diagonal groups has norm
at most one.

With \(N\) groups, the strict lower projection between groups
is obtained by left and right unitary phases
\(\ee^{\ii jt},\ee^{-\ii kt}\) on the group indices, integrating
against \(\sum_{l=1}^{N-1}\ee^{-\ii lt}\) with normalized measure.
This polynomial is bounded by \(\min(N,C/\abs t)\) for
\(0<\abs t\le\pi\). Its \(L^1\) norm is \(O(\log(2+N))\).
This proves \eqref{eq:triangle}, so the adaptive leading term
costs \(O(E)\) by \(\log(2+\nu)\le a\).

For the fixed formula we need a bound independent of \(\nu\).
Count block rows with \(T+j\le b\). There are \(O(M)\), and
each truncated block row has norm at most one before multiplication
by \(e(x)/x\). For \(x>\ee^b\), positivity of the coefficients
and \(x_j\le b\) in \eqref{eq:formula} give
\[
 0\le R(x)\le 2R(\ee^b)\lesssim\ee^{\theta b}
\]
by \eqref{eq:scalar} and \(h(b)\le H_0+1\).
Consequently \(\abs{e(x)}/x\lesssim x^{-\beta}\) there, and
the remaining row bounds sum geometrically to \(O(\ee^{-\beta b})\).
The total is \(O(M E/a+\ee^{-\beta b})=O(E)\).
The other triangular direction follows by interchanging the two
sides.

\subsection{One high and one low spectrum}
For the left high side use the rectangles
\[
 x\ge\ee a,\ 0\le y<a,\qquad
 a\le x<\ee a,\ 0\le y<a/\ee .
\]
On each rectangle \(y/x\le\ee^{-1}\). Expand
\((e(x)-e(y))/(x-y)\) using the geometric series in \(y/x\).
The left multiplier \(e(x)/x\) costs \(O(E/a)\). For the other
term use \(1/x\le1/a,\ \abs{e(y)}\lesssim E\). All terms
separate, and their norms are summable, including at \(y=0\).
The remaining mixed rectangle is a neighboring block. Interchange
the sides for the reverse direction.

These estimates partition the matrix when the neighboring
estimate is used for high--high pairs of distance at most two
and for the last mixed rectangle in either direction. They prove
\(\norm{Y_e}\lesssim E\).
Since \(L=M-K_\theta\), this completes the rational upper bounds
in Theorems~\ref{thm:main} and \ref{thm:extended}.
The input-dependent construction used only \(\norm D_1\le r\)
in addition to the two operator norm bounds.

\section{Consequences and examples}\label{sec:consequences}

\begin{cor}[Approximation to a tolerance]\label{cor:cost}
For fixed \(r\), let \(m_{\calS},m_{\calA},m_{\calF}\) denote
the least integer budgets for which the three minimax errors
are at most \(\eps\), respectively. Put
\(H=\log(1/\eps)\), \(c=4\pi^2\theta(1-\theta)\).
As \(\eps\downarrow0\),
\[
 \begin{aligned}
 c m_{\calS}&=H^2-2\theta H\log H+O_\theta(H),\\
 c m_{\calA}&=H^2+O_{\theta,r}(H),\\
 c m_{\calF}&=H^2+2\theta H\log H+O_\theta(H).
 \end{aligned}
\]
Consequently
\[
 m_{\calF}-m_{\calS}
   =\frac{H\log H}{\pi^2(1-\theta)}+O_\theta(H),\qquad
 \frac{m_{\calF}-m_{\calA}}{m_{\calF}-m_{\calS}}\longrightarrow\frac12 .
\]
\end{cor}
\begin{proof}
With \(x=\sqrt{cm}\), the negative logarithms of the errors
are \(x+\theta\log x+O_\theta(1)\), \(x+O_{\theta,r}(1)\),
and \(x-\theta\log x+O_\theta(1)\). Monotonicity in \(m\)
and the vanishing spacing of successive \(x\)'s give the same
formulas with the left side replaced by \(H\) at the first
admissible indices. Substitute \(x=H+O_{\theta,r}(\log H)\)
in each logarithm and square.
\end{proof}

The three budgets have ratios tending to one. The differences
between them retain the effect of choosing a formula after seeing
the input. No cost for solving shifted systems or for locating
the quadrature nodes is included in these budgets.

\begin{ex}[A computable positive update]\label{ex:example}
In \eqref{eq:star0} take
\[
 t_i=\begin{cases}
 -H/\theta+\pi\sqrt{(i-1/2)/\theta},&i-1/2\le\beta n,\\
 H/\beta-\pi\sqrt{(n-i+1/2)/\beta},&i-1/2>\beta n.
 \end{cases}
\]
These are the inverse cumulative masses.
Use the largest \(c_0\le1\) with \(\norm u\le1\), bounded
away from zero by \eqref{eq:localsum}. Table~\ref{tab:sample}
gives the scaled least output eigenvalue computed from the
two positive matrices. The accompanying integer check isolates the roots of
\(1+\sum_i u_i^2/(\eta z_i^2-\lambda)=0\), constructs the
spectral projections from entries \(u_i/(\lambda-\eta z_i^2)\)
of eigenvectors, and verifies inertia at both ends of every
rounding interval. The table illustrates the lower bound.
The limiting constant remains undetermined.
\end{ex}
\begin{table}[htbp]
\centering
\caption{The value of \(n^{\theta/2}\exp(2\pi\sqrt{\sigma n})\,
\lambda_{\min}(A^\theta-B^\theta)\) in Example~\ref{ex:example}.}
\label{tab:sample}
\begin{tabular}{crr}
\toprule
 \(n\)&\(\theta=1/3\)&\(\theta=2/3\)\\
\midrule
4 &5.960283&3.617174\\
9 &5.607214&3.049205\\
16&5.407358&2.824466\\
25&5.295844&2.713716\\
\bottomrule
\end{tabular}
\end{table}

The estimates leave open the exact asymptotic constants for the
three full classes. In the adaptive problem the two changes in
scale also raise the question of a limiting transition law when
\(r/(M\log M)\) or \(r/M^2\) tends to a positive constant.

\subsection*{Updating a frame built from integer divisors}
In the construction of \cite[Section~1]{H33}, an integer label
\(k\) contributes the row \(f_k(t)(1,k,\ldots,k^{q-1})\) to
a matrix \(N\) with \(q\) columns. Here \(f_k(t)\) is the average of
\(\exp(\mathrm i t\log(d/e))\) over ordered factorizations
\(de=k\) with \(d,e\ge2\). At a point where \(N\) has full
column rank, \(G=N^*N\) is positive definite and \(NG^{-1/2}\)
has orthonormal columns. Append a nonzero row \(w^*\) to obtain
\(N_+\). For instance, the labels \(4,25,10,39\) at \(t=0\) with
\(q=2\) give the first matrix below. Adding \(9\) gives
\(w=(1,9)^{\mathsf T}\), since \(f_9=1\), and hence
\[
 G=\begin{pmatrix}4&78\\78&2262\end{pmatrix},\qquad
 G_+=N_+^*N_+=G+ww^*=\begin{pmatrix}5&87\\87&2343\end{pmatrix}.
\]
In any column dimension, direct multiplication gives
\[
 G^{-1}-G_+^{-1}=\frac{(G^{-1}w)(G^{-1}w)^*}{1+w^*G^{-1}w},
 \qquad \delta=\frac{\norm{G^{-1}w}^2}{1+w^*G^{-1}w}.
\]
Here \(\delta\) is the operator norm of the rank-one change.
Apply Theorem~\ref{thm:main} with \(A=G^{-1}/\delta\),
\(B=G_+^{-1}/\delta\), \(X=I\), \(r=1\) and \(\theta=1/2\).
If \(L\) approximates \(\sqrt A-\sqrt B\) with error at most
\(\eta\), then
\[
 \big\|N_+G_+^{-1/2}-N_+(G^{-1/2}-\sqrt\delta\,L)\big\|
 \le \norm{N_+}\sqrt\delta\,\eta .
\]
Thus the three upper bounds control the error in updating the
frame. In particular a formula chosen for the normalized pair
allows \(\eta\le C\exp(-\pi\sqrt m)\) for sufficiently large \(m\),
uniformly in \(q\). The two-column example illustrates the
reduction. Sharpness on this arithmetic subclass would require
separate lower bounds.

\appendix
\section{A direct compact-interval construction}\label{sec:compact}

We prove the particular scalar bound used in \eqref{eq:low}.
There is a real rational function of type \((l,l)\), with poles
only on the negative real axis, approximating \(x^\theta\) on
\([0,1]\) to error at most \(C_\theta\exp(-2\pi\sqrt{\theta l})\),
locally uniformly in \(\theta\). The proof uses the same contour
formula as the fixed bound, with a polynomial for the analytic
part at the right endpoint.

Let \(L=2\pi\sqrt{\theta l}-K\) for a large constant \(K\)
depending only on a compact subinterval of exponents, and use
\[
 h(x)=L+\theta x,\qquad
 s(z)=(Lz+\theta z^2/2)/(2\pi^2),\qquad q(z)=\ee^{2\pi\ii s(z)} .
\]
For large \(l\), take \(\ell_0\) with \(10\le h(\ell_0)\le15\)
and \(b\in[1,2]\) so that both \(s(\ell_0),s(b)\) are half-integers.
Indeed \(s'=h/(2\pi^2)\) on the line, so each indicated interval
has phase length greater than one. Take the nodes with \(s(x_j)\)
integral in between. Their number is
\[
 n=\frac{h(b)^2-h(\ell_0)^2}{4\pi^2\theta}
      \le L^2/(4\pi^2\theta)+O_\theta(L).
\]
Use \eqref{eq:formula} with \(\psi=s\) and \eqref{eq:contour}
with \(\delta=1/h\). In fact
\(\abs{q(x+\ii y)}=\ee^{-yh(x)/\pi}\). On each original
vertical segment \(Q=q/(1-q)\) is bounded, since the change
of real phase from its half-integer is at most
\(y^2/(4\pi^2)\le1/4\).

For \(0<\lambda\le1\), the left tail and left vertical segment
cost \(O(\ee^{-L})\). On the graph use the same raising argument
as in Lemma~\ref{lem:scalar}, now with
\(\ee^{\theta x-h(x)}=\ee^{-L}\).
A crossed pole at \(\log\lambda+\ii\pi\) costs \(O(\ee^{-L})\),
and the raised integral costs at most
\(C\ee^{-L}\int_{\ell_0}^b\ee^{-h(x)/\pi}\,\dd x=O_\theta(\ee^{-L})\).
If \(\log\lambda<\ell_0+1\), keep the first three units at the
original height as before. There is no right endpoint difficulty
because \(\log\lambda\le0\) and \(b\ge1\). The lower path gives
the same estimates.

The only terms of \(f(\lambda)-R(\lambda)\) still to account
for are the right real tail and the two original right vertical
terms. Together they are
\[
 \int_b^\infty F_\lambda(x)\,\dd x+
 2\Rea\int_b^{b+\ii(\pi-1/h(b))}F_\lambda(z)Q(z)\,\dd z .
\]
For \(\Rea z\ge b\) replace
\(\lambda/(\lambda+\ee^z)\) by
\(\sum_{k=1}^J(-1)^{k+1}\lambda^k\ee^{-kz}\) with
\(J=\lceil L\rceil\). The omitted integrand is bounded by
\(C\ee^{-(J+1-\theta)\Rea z}\), also on the vertical segments.
This supplies a real polynomial of degree at most \(J\) to add
to \(R\), with total error \(O_\theta(\ee^{-L})\).
The new numerator degree is at most \(n+J\le l\) for sufficiently
large fixed \(K\). At zero the formula is exact.
All constants in this argument can be chosen on a compact
subinterval of \(0<\theta<1\). In the main proof the remaining
dependence on \(\theta\) arises from the beta and Fourier factors,
the slopes \(\theta,\beta\), and the lengths bounded using their
reciprocals. The same local uniformity follows.

\subsection*{Verification files}
The directory \texttt{anc/} contains the verification programs,
reference outputs, instructions in \texttt{README.txt} and a run log
in \texttt{replay.txt}. The scripts \texttt{two\_diagonals.py} and
\texttt{cgi\_frame.py} check the opening example and the Gram
matrix update, respectively. The program \texttt{table\_intervals.py}
certifies the eight rounded entries in Table~\ref{tab:sample}.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected its scope for the Complex Geometry of Integers series. He approved the two diagonal inputs and the emphasis on the asymptotic saving in extra degree. He requested the connection with the series and the inclusion of verification programs and logs.

OpenAI's ChatGPT and Codex assisted with mathematical development, including the three minimax estimates, the trace norm and exceptional-value extensions, the contour estimates and the compact-interval construction. They also assisted with the opening example, the divisor-frame application, proof review, comparison with prior work, verification software and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}